\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathcal N}
\newcommand{\td}{\operatorname{trdeg}}
\newcommand{\acl}{\operatorname{acl}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\D}{\mathcal D}

\newcommand{\dd}{\mathrm d}
\newcommand{\e}{\exp}
\newcommand{\kk}{\overline{\Q}}
\newcommand{\dimq}{\dim_{\Q}}
\title{Reduction to one unknown in nested\\exponential equations}
\author{Christopher D. Long\\[3pt]\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}}
\date{January 2, 2027}
\begin{document}
\maketitle
\begin{abstract}
Assume complex Schanuel. We characterize when two rationally independent complex numbers generating a graph field of transcendence degree two can be obtained by successive isolated scalar exponential-polynomial solves. The tests concern a power map on a curve, rationality of a coefficient field, and poles. Only finitely many directions need be tested from the given algebraic locus. Failure leaves both transcendence degrees intact. We disprove the converse of a previous simple-ramification obstruction, and show that permitting divisions inside the expressions gives an extension of countably infinite transcendence degree. A flag criterion treats arbitrary finite argument rank. Over strong exponential bases the plane test also characterizes Kirby's depth one, and yields a two-coordinate example of depth greater than one with a positive real exponential point.
\end{abstract}

\section{The plane criterion}
Let $k=\kk\subset\C$. In a scalar step over the current field, take any isolated complex common zero of a finite system of equations in one unknown. Terms are formed using coefficients, addition, subtraction, multiplication and the exponential function, with arbitrary finite nesting. Adjoin the zero and take algebraic closure in $\C$. Starting at $k$, the union over finite towers is $\N_1$ of \cite{Nested}. Allowing division by expressions nonzero at the chosen solution gives a field denoted by $\D_1$. In both cases towers concatenate, so the fields are algebraically closed, and $\e c$ for a previously obtained $c$ is available by another scalar solve. Selecting an algebraic function of the current unknown inside a term is a separate operation.

For a finite-dimensional rational subspace $A\subset\C$, put
\[
 K_A=\acl\big(k(A,\e A)\big),\qquad \delta(A)=\td_k K_A-\dimq A .
\]
Closures are field-theoretic in $\C$. We assume complex Schanuel (SC), that $\delta(A)\ge0$ for all $A$, except where explicitly stated. Call $A$ \emph{tight} if $\delta(A)=0$. Let $H=\Q x+\Q y$ be a tight plane. Write $U=\e x$, $V=\e y$, so
\[
 M=k(x,y,U,V),\qquad \td_k M=2 .
\]
We characterize membership of the whole pair in either tower. In particular, an isolated solution of polynomial equations in $(x,y,\e x,\e y)$ over $k$ with rationally independent $x,y$ gives a tight plane by Lemma~\ref{eval}, listing both exponential inputs even if one occurs only in a redundant identity. For a system involving further independent exponential arguments, two unknowns need not give a plane. Section~\ref{flags} treats that distinction.

A direction is given by a primitive pair $(m,n)\in\Z^2$, up to sign. Put
\[
 s=mx+ny,\qquad Y=U^mV^n,\qquad T=px+qy
\]
where $(p,q)$ completes $(m,n)$ to a unimodular matrix. If $s,Y$ are dependent over $k$, the line is tight. Otherwise define
\[
 C_s=\acl(k(s)),\quad L_s=C_s(Y,T),\quad d=[L_s:C_s(Y)],
 \quad R=\e(s/d).
\]
The degree is finite. The following tests apply when no line is tight.
\begin{enumerate}
\item[(i)] Require $L_s=C_s(R)$. Equivalently, the smooth projective curve of $L_s$ over $C_s$ maps by $Y$ to the projective line with no ramification outside $0,\infty$.
\item[(ii)] Express $T$ as a rational function of $R$ over $C_s$, in coprime form with monic denominator. Let $B$ be generated over $k$ by $s$ and all these coefficients. Require $B$ to be a rational function field in one variable over $k$.
\item[(iii)] For $\N_1$ additionally require $T$ to be a Laurent polynomial in $R$. On the smooth projective curve of $B$, the union of the poles of $s$ and all Laurent coefficients must have at most two points.
\end{enumerate}
In (iii) the two coefficient lists generate the same field and have the same pole union after including $s$. Multiplication of $R$ by a root of unity, reversing the direction or replacing $T$ by another complement preserves these tests. Indeed the changes use inversion of the indeterminate, constant rescaling and addition of a rational multiple of $s$ to a rescaled $T$.

\begin{theorem}\label{plane}
Let $\mathcal F$ be $\N_1$ or $\D_1$. Then $K_H\subseteq\mathcal F$ if and only if there is a tight line or some direction passes the indicated tests. Otherwise
\[
 \td_{\mathcal F}\mathcal F K_H=2 .
\]
In the absence of a tight line, a positive answer needs only one isolated scalar solve over $k$ followed by evaluation and algebraic closure. The solve has nesting depth at most three for $\N_1$ and at most two for $\D_1$. From the algebraic locus over $k$ of $(x,y,U,V)$ the direction search reduces to finitely many tests.
\end{theorem}

Thus in the negative case every transcendental element of $K_H$ stays transcendental over the scalar tower, and Lemma~\ref{iso} supplies a solve in two unknowns. The cover in (i) uses the field generated by the complementary coordinate, without adjoining its exponential or unrelated algebraic extensions. To verify the equivalence, let $a,b$ count the points over zero and infinity. In characteristic zero the Riemann--Hurwitz formula \cite[Tag 0C1B]{Stacks} gives $2g-2=-a-b$ if there is no other ramification. Thus $g=0$ and $a=b=1$. A parameter with a simple zero and pole at those points has $d$th power equal to $Y$ up to a constant. The field $C_s$ is algebraically closed. The converse follows from the power map. This also covers $d=1$.

\paragraph{Context.}
Kirby \cite[Sections 5, 7, 8 and 10]{Kirby} studies generation in strong extensions and asks about perfectly rotund varieties of depth greater than one. Generic solutions of iterated exponential equations are studied in \cite{DFT}. Kramarenko-Byrd \cite{KB} treats unary reversion of Puiseux germs with a variable source. The present question concerns fixed complex numbers. The scalar-slope welfare result \cite{Welfare}, argument bounds \cite{Towers} and nested hierarchy \cite{Nested} led to the simple-ramification criterion of \cite[Proposition 3]{Ram}. That criterion suffices for the welfare application. Its literal converse fails, even for algebraically independent $x,y$, as shown in Section~\ref{examples}. The extra information needed for an equivalence comes from the allowed expressions for the second argument.

\section{Tight spaces and scalar evaluations}\label{pred}
A rational basis and its exponentials generate $K_A$ up to algebraic closure, by clearing denominators. Submodularity \cite[Lemma 7.1]{Kirby} gives
\begin{equation}\label{sub}
 \delta(A+B)+\delta(A\cap B)\le\delta(A)+\delta(B).
\end{equation}
Indeed $K_{A+B}=\acl(K_AK_B)$ and $K_{A\cap B}\subseteq K_A\cap K_B$. For tight $A,B$ their sum and intersection are tight by SC, and
\begin{equation}\label{inter}
 K_A\cap K_B=K_{A\cap B}.
\end{equation}
An extra transcendental element in the intersection would make the transcendence degree bound strict. Both fields in \eqref{inter} are algebraically closed.

\begin{lemma}\label{eval}
Start over $K_A$ with $A$ tight, or over a subfield. Evaluate a scalar solve at a chosen zero $w$, listing exponential inputs in order of evaluation. For a prefix let $P$ be the span of $A$ and the inputs so far. Then $\delta(P)\le1$. The endpoint $P$ is tight and $w\in K_P$. For a solve in $h$ unknowns the endpoint assertion still holds and the prefix bound is $h$.
\end{lemma}
\begin{proof}
We recall \cite[Lemmas 3 and 4]{Nested}. Retain each input that increases rational rank. A discarded exponential is algebraic over $K_A$ and earlier retained exponentials. Inputs are computed from the unknowns and previous exponential values. Thus $r$ retained inputs cost at most $h+r$ degrees over $K_A$.

At the endpoint write the retained tuple as $Nv$ with $N>0$ clearing denominators so that every input is $a_i+M_i v$ with $a_i\in A$ and $M_i$ integral. On the algebraic locus of $(w,v,\e v)$ over $K_A$ use coordinates $(W,Z,Y')$. Replace exponential values by $\e(a_i)(Y')^{M_i}$. The identities equating their computed inputs to $a_i+M_i Z$ and the output equations hold on the locus near the point, by genericity and nonvanishing of denominators. They need not hold on an unrestricted neighborhood in $W$. On $Y'=\e Z$ they reconstruct the evaluation in order. Isolation fixes $W$ locally, and the retained inputs then fix $Z$ and $Y'$.

The generic point is smooth in characteristic zero. The $r$ analytic graph equations cut out an isolated point, so the dimension is at most $r$ by the analytic Nullstellensatz \cite[Corollary 3.9, author version]{AS} and the height theorem \cite[Tag 00KD]{Stacks}. Hence $\td_{K_A}K_P(w)\le r$, with equality already for $K_P$ by SC. This proves the assertions also when $r=0$.
\end{proof}

\begin{lemma}\label{iso}
If $A\subset J$ are tight and $s_1,\ldots,s_r$ represent a rational basis of $J/A$, the tuple is an isolated complex solution of polynomial equations in the tuple and its exponentials over $E=K_A$. One may take $r$ equations with nonsingular Jacobian after exponential substitution.
\end{lemma}
\begin{proof}
For completeness we give the converse argument of \cite[Proposition 4]{Towers}. Write $s=(s_i)$ and $F=E(s,\e s)$. If the rows of derivatives after substitution of all polynomial relations over $E$ fail to span, a nonzero null vector over $F$ prescribes the values of an $E$-derivation $\partial$ on $s$, with $\partial(\e s_i)=(\e s_i)\partial s_i$. The relations make this well defined. Put $C=\ker\partial$. A unimodular integral change of basis leaves $r-l$ arguments in $C$ and $l>0$ independent modulo $C$, since the lattice of constant combinations is saturated. The exponential differential identities persist, and constant arguments have constant exponentials. SC applied with $A$ gives $\td_E C\ge r-l$. Ax's differential theorem \cite[Theorem 3]{Ax}, also \cite[Theorem 5.1]{Kirby10}, gives $\td_C F\ge l+1$, contradicting $\td_E F=r$. Choose independent rows and apply the inverse function theorem.
\end{proof}

\section{Descent to a single parameter}\label{flags}
We give the general form of the argument, including the case of larger argument rank. For a strict tight inclusion $A\subset J$ put $E=K_A$ and $r=\dimq(J/A)$. Call the inclusion \emph{admissible} for the chosen language if $r=1$, or if it has the following description. For some ordered rational basis $s_1,\ldots,s_r$ modulo $A$, some $N\ge1$ and a parameter $a$ transcendental over $E$, set $R_i=\e(s_i/N)$. Require
\begin{align}
 &s_1=f(a),\quad f\in E(Z)\ \text{nonconstant},\nonumber\\
 &s_j\in E(a)(R_1,\ldots,R_{j-1})\quad (2\le j\le r),\qquad
 a,R_1,\ldots,R_{r-1}\ \text{independent over }E .\label{tri}
\end{align}
Independence here is algebraic. For $\N_1$ require $f$ Laurent polynomial and
\[
 s_j\in E[a^{\pm1},R_1^{\pm1},\ldots,R_{j-1}^{\pm1}].
\]
In particular $a$ is algebraic over $E(s_1)$. These conditions are about ordinary fields and specified exponential roots at the given point.

\paragraph{Coefficient descent.}
We isolate the field argument so that the base of the tower may be larger than the base of the answer. Let $E\subseteq E'$ be algebraically closed fields of characteristic zero. Take a tuple $W$ of independent indeterminates over $E'$, put $F=E'(W)$, and take indeterminates $R_1,\ldots,R_h$ over $F$. Suppose $u\in F$ is nonconstant in $W$ and $v_i\in F(R_1,\ldots,R_h)$ are a finite list algebraic over $E(u,R_1,\ldots,R_h)$. Express each $v_i$ in reduced rational form in the $R$ variables, with denominator of leading coefficient one for a fixed monomial order. Let $B$ be generated over $E$ by $u$ and all these coefficients.

We claim that $B=E(a)$ for some parameter $a$. If $u$ and the coefficients belong to $E'[W^{\pm1}]$, we can arrange that they belong to $E[a^{\pm1}]$. Here the notation in $W$ permits Laurent powers in every variable.

First, every $E(u)$-derivation of $F$ extends by zero on the $R$ variables and kills each $v_i$ by separability. For a nonzero reduced fraction $p/q$ this gives $q\,\partial p=p\,\partial q$, so $q$ divides $\partial q$. The leading normalization gives $\partial q=0$ since differentiation of coefficients can only lower the leading monomial once its coefficient is killed. Then $\partial p=0$. The common constants of these derivations are precisely the elements algebraic over $E(u)$, as one sees by extending a transcendental element to a transcendence basis. Thus $\td_E B=1$. For a Laurent expression the same conclusion follows directly by comparing coefficients.

Next take the $E$-algebra $B_0$ generated by the indicated finite list including $u$. Write its generators as quotients in $W$ with coefficients in a finitely generated $E$-subalgebra $D$ of $E'$, using monomial denominators in the Laurent case. Choose $W_j$ with $\partial u/\partial W_j\ne0$. Invert in $D$ one nonzero coefficient of every denominator and of the numerator of this partial derivative. The resulting nonzero finite type algebra has an $E$-point by the Nullstellensatz. Apply this point to the coefficients, and then give all $W$ except $W_j$ values in $E$ that keep these same polynomials nonzero as polynomials in $W_j$. This is possible by infinitude, with nonzero values for inverted variables. These maps act on a localization of $D[W]$ containing $B_0$, so all polynomial identities between the generators survive.

Writing $z=W_j$ gives an $E$-map $B_0\to E(z)$ whose image of $u$ is nonconstant. Its kernel is zero, since a nonzero prime in a one-dimensional affine domain would give a quotient of transcendence degree zero. Thus $B$ embeds into $E(z)$. By L\"uroth's theorem it is rational. Equivalently, its smooth projective curve is dominated by $\PP^1_z$ and hence has genus zero by Riemann--Hurwitz, so is a projective line over $E$ \cite[Tags 0C1B and 0C6L]{Stacks}. In the Laurent case all chosen generators pull back to Laurent polynomials in $z$. Every pole downstairs has a preimage pole upstairs under the surjective map of projective curves, so their union downstairs has at most two points. Put them at $0,\infty$ by a choice of coordinate $a$ on that line. Taking this coordinate back in the original field $B$ proves the claim. Only the coefficient algebra was embedded in one variable. No specialization of the exponential map is involved.

\begin{lemma}\label{cross}
Let $A\subset H$ be tight. Start with $A$ and list exponential inputs from an evaluation using one scalar $w$ over $E=K_A$, in either language. Suppose the successive spans $P$ first reach a tight intersection $J=P\cap H$ strictly larger than $A$. Then $A\subset J$ is admissible. Isolation of the evaluation is unnecessary.
\end{lemma}
\begin{proof}
The case $r=1$ is automatic. For $r\ge2$ let $j_1<\cdots<j_r$ be the indices where the intersection increases, up to this first tight return. Choose $s_i$ in each new intersection extending the earlier basis modulo $A$. Each replaces the corresponding actual input as a basis element since the intersection dimension increases by one. At all other rank increases keep the actual inputs. Let $P_-$ be the span just before $j_r$ and $b_1,\ldots,b_l$ the other retained inputs there. Then
\[
 1\ge\delta(P_-)\ge\delta(P_-\cap H)\ge1
\]
by the prefix count, \eqref{sub} and the choice of the first tight return. Choose $N$ clearing the rational coefficients of every input before $j_r$ in this adapted basis modulo $A$. Put $Z_i=\e(b_i/N)$ and $F=E(w,Z_1,\ldots,Z_l)$.

All previous exponential values are Laurent monomials in the corresponding roots times constants from $E$. In particular the input at $j_i$, before its exponential is taken, belongs to $F(R_1,\ldots,R_{i-1})$. The same holds for $s_i$ by its linear expression in this and earlier inputs modulo $A$. For division-free terms these expressions lie in
\begin{equation}\label{ring}
 E[w,Z_1^{\pm1},\ldots,Z_l^{\pm1},R_1^{\pm1},\ldots,R_{i-1}^{\pm1}].
\end{equation}
This also applies to $i=r$, without using the exponential at $j_r$. Since $K_{P_-}$ lies in the algebraic closure of the field of all displayed generators,
\[
 l+r=\td_E K_{P_-}\le\td_E F(R_1,\ldots,R_{r-1})\le l+r .
\]
Hence the generators are independent. In particular $s_1\in F$ is transcendental over $E$, since the first intersection above $A$ has predimension one. The $r$ elements $s_1,R_1,\ldots,R_{r-1}$ form a transcendence basis of $K_J/E$.

Apply coefficient descent with $E'=E$, $W=(w,Z_1,\ldots,Z_l)$, $u=s_1$ and the list $s_2,\ldots,s_r$. Algebraicity follows from the transcendence basis just proved. Each rational expression uses only preceding $R$ variables, and reduction to coprime form introduces no later variable. In \eqref{ring} we may take Laurent coefficients directly. The resulting parameter $a$ is algebraic over $E(s_1)$ and generates the coefficient field. This proves \eqref{tri}, including independence and the asserted ring version.
\end{proof}

\begin{theorem}\label{flag}
For any finite-dimensional tight $H$, the inclusion $K_H\subseteq\mathcal F$ holds exactly when $H$ admits a flag of admissible tight inclusions from zero. For a finite tuple $u$ belonging to some tight graph field, apply this test to the smallest tight $H$ with $u\subset K_H$. This characterizes scalar reducibility of the tuple, in particular for the coordinates of any isolated two-unknown nested solve over $k$.
\end{theorem}
\begin{proof}
If $K_H\subseteq\mathcal F$, a finite tower captures a basis of $H$ and its exponentials. Starting at any already reached tight $A\subsetneq H$, replay this tower, taking the spans of the inputs beginning with $A$. Lemma~\ref{eval} gives tight endpoints and the last one contains $H$ by \eqref{inter} and tightness. Stop at the first prefix with tight intersection strictly larger than $A$. The solve containing that prefix may start with a larger tight space $A'$ whose intersection with $H$ equals $A$.

Here care is necessary with the earlier coefficients. Apply Lemma~\ref{cross} to $A'\subset A'+H$. For each prefix $P\supseteq A'$ one has
\[
 P\cap(A'+H)=A'+(P\cap H).
\]
For any $A\subseteq I\subseteq H$ we have $\delta(A'+I)=\delta(I)$. Indeed the transcendence degree of $K_H$ over $K_{A'}$ equals its degree of transcendence over $K_A$ by tightness of the sum, so every transcendence basis of $K_I/K_A$ stays independent over $K_{A'}$. Dimensions add modulo $A$ as well. Thus the first return is $A'+J$ with $J=P\cap H$ tight.

To descend to $A\subset J$, take representatives $s_i$ in $J$ in Lemma~\ref{cross} for the larger base $A'$. This is possible by the intersection formula above. If $r>1$, the count gives independence of $s_1,R_1,\ldots,R_{r-1}$ over $K_{A'}$. They belong to $K_J$ and their number is $\dimq(J/A)=\td_{K_A}K_J$. Thus they are also a transcendence basis over the smaller field $K_A$ in $K_J$. Apply coefficient descent to the expressions before the parameter choice in Lemma~\ref{cross}, now with
\[
 E=K_A,\quad E'=K_{A'},\quad W=(w,Z_1,\ldots,Z_l),\quad
 u=s_1,\quad (v_1,\ldots,v_{r-1})=(s_2,\ldots,s_r).
\]
The basis over $K_A$ gives the required algebraicity over $E(u,R_1,\ldots,R_{r-1})$, while independence over $K_{A'}$ ensures $u$ is nonconstant in $W$. The result gives admissibility over $K_A$, including Laurent coefficients if required. The rank-one case is automatic.

Repeating with $J$ in place of $A$ terminates by dimension. In particular if $H$ is a plane without tight lines, the first step of this proof already gives admissibility over $k$ for any tower starting at an auxiliary tight space disjoint from $H$ and ending at a space containing $H$.

Conversely, at a tight step of rank one use Lemma~\ref{iso}. In \eqref{tri} with divisions, take the unknown $w$ with chosen value $a$ and compute $s_1=f(w)$, then the successive $s_i$ by the indicated expressions. Without divisions take any $w$ with $\e w=a$, using $\e(-w)$ for $a^{-1}$ and $\e(-s_i/N)$ for the inverse roots. Substitute into the equations of Lemma~\ref{iso}. All denominators are nonzero near the chosen value, and the first coordinate has nonzero derivative there, since $a$ is transcendental over $E$ and $f$ is nonconstant in characteristic zero. Thus the substituted solution is isolated, even simple for at least one equation. Further scalar evaluations and algebraic closure supply $K_J$.

Finally \eqref{inter} gives the unique smallest supporting space by minimizing dimension. If $u$ is captured by a scalar tower, its tight endpoint contains this space by minimality. Conversely a flag for that space supplies $u$. Lemma~\ref{eval} gives a finite tight support for an isolated solve in any finite number of unknowns.
\end{proof}

\paragraph{Residual transcendence degree.}
Inside a tight $H$ let $H_*$ be the sum of all tight subspaces admitting such flags from zero. A finite subsum suffices. Tightness, concatenation and Theorem~\ref{flag} show that $H_*$ itself admits a flag. Then
\[
 K_H\cap\mathcal F=K_{H_*},\qquad
 \td_{\mathcal F}\mathcal F K_H=\dimq H-\dimq H_* .
\]
Indeed a finite scalar tower from zero has endpoint $P$ with $K_P\subseteq\mathcal F$, since every evaluated input and exponential can be retained by further scalar evaluations. Thus $H\cap P\subseteq H_*$ by Theorem~\ref{flag}. Apply \eqref{inter} for the intersection and tightness of $H+P$ for the degree. One may first concatenate a tower capturing $H_*$, so the intersection of the spaces equals $H_*$ thereafter. Pass to finite lists of coefficients.

\section{The intrinsic tests and a finite direction bound}\label{bound}
\begin{proof}[Proof of Theorem~\ref{plane}, apart from finiteness]
A tight line gives a two-step flag with rank-one increments. Otherwise the only possible flag consists of one rank-two step. In \eqref{tri} one may take $s_1=s$ primitive and $s_2=T$ as in Section 1. Indeed a rational rescaling of the first input is absorbed into $f$ and the common root denominator, and any complementary direction is a rational linear combination of the original pair. These changes preserve the Laurent condition.

Suppose \eqref{tri} holds. Write $R_N=\e(s/N)$. Since $a$ is algebraic over $k(s)$, we have
\[
 C_s(Y)\subseteq C_s(Y,T)\subseteq C_s(R_N).
\]
The extension $C_s(R_N)/C_s(Y)$ is cyclic of degree $N$, since $Y$ is transcendental over $C_s$. Its unique intermediate field of degree $d$ is $C_s(R_N^{N/d})=C_s(R)$. Moreover $T\in k(a)(R)$ by the same root-of-unity invariance over $k(a)$, which contains all roots of unity. In the Laurent case only multiples of $N/d$ occur among the exponents of $R_N$, so the resulting coefficients are still Laurent in $a$. Thus $B\subseteq k(a)$ is rational by L\"uroth, and the pullback argument of Lemma~\ref{cross} gives the pole condition. Conversely choose a parameter $a$ of $B$, putting the poles in $\{0,\infty\}$ when required. Taking $N=d$ gives \eqref{tri} since $Y$ is transcendental over $C_s$. In the scalar substitution the only nested exponentials needed are the optional $\e(\pm w)$ for the Laurent parameter, then $\e(\pm s/d)$ and finally $\e T$. The value $\e s$ is a power of $R$.

If the tests fail, every tight endpoint of a scalar tower meets $H$ in zero or $H$ by \eqref{sub}. The latter is impossible by the necessity proof of Theorem~\ref{flag}, which only needed a tower endpoint containing $H$. The sum is tight, so $K_H$ retains degree two over that endpoint field. Every relation uses finitely many coefficients. This proves the dichotomy.
\end{proof}

\paragraph{Preliminary reductions.}
Tight lines are exactly the rational zeros in $\PP^1$ of the vector-valued quadratic
\begin{equation}\label{quad}
 (m\,\dd x+n\,\dd y)\wedge(m\,\dd U/U+n\,\dd V/V)
 \quad\text{in }\textstyle\bigwedge^2\Omega_{M/k}.
\end{equation}
This is the differential criterion for algebraic dependence in characteristic zero. The identically zero case gives a tight line immediately. A nonzero quadratic has at most two projective roots over an algebraic closure, so only their rationality needs testing.

Suppose henceforth there is no tight line. If $\td_k k(x,y)=1$, then $s$ is transcendental and $T$ is algebraic over $k(s)$ in every direction. Thus $d=1$ and $B=k(x,y)$. The test is just rationality of this curve, with at most two poles in the union for $x,y$ in the division-free case. An invertible linear change preserves that union. Additive transcendence degree zero would give a tight line.

Suppose now $x,y$ are independent. Set $D=[M:k(x,y)]$ and take the normalization $X$ of the projective $(x,y)$-plane in $M$. This is a normal projective surface finite over $\PP^2$ by finiteness of integral closure for affine algebras over a field in finite field extensions. Here $M/k(x,y)$ is finite because $M$ is finitely generated and has transcendence degree two. The divisor vectors
\[
 \lambda_E=(\operatorname{ord}_E U,\operatorname{ord}_E V)
\]
as $E$ runs over prime divisors have rank two. Otherwise some nontrivial monomial has zero divisor, hence is constant by normality and projectivity, giving a tight line. Choose two independent rows and let $\Lambda$ be the resulting matrix.

\begin{lemma}\label{places}
For either chosen divisor $E$, outside a finite set of directions there is a normalized discrete valuation $v$ of $M$ trivial on $k(s)$ with $(v(U),v(V))=\lambda_E$.
\end{lemma}
\begin{proof}
If the image of $E$ is not the line at infinity, take $\operatorname{ord}_E$ unless the image is a line $mx+ny=c$. Only that direction can give a constant restriction of $s$, since a finite map does not contract $E$.

If the image is the line at infinity, let $P=[-n:m:0]$. One cannot just take $\operatorname{ord}_E$, since $s$ has a pole generically along $E$. Outside finitely many $P$ choose a point $Q$ of $E$ over $P$ where $X,E$ are smooth, the map of $E$ to the line is unramified, and no other component of the zero or pole divisors of $U,V$ or of the inverse image of infinity passes through $Q$. The excluded images are finite by normality, separability and intersection of distinct curves. In homogeneous coordinates $[X_0:X_1:X_2]$ choose a linear form $l$ nonzero at $P$ and put
\[
 h=X_2/l,\qquad q=(mX_0+nX_1)/l .
\]
At $Q$ write $h=t^e u$ for a local equation $t$ of $E$, a unit $u$ and $e>0$. The parameters $t,q$ are regular since $q$ restricts to a uniformizer on $E$. In the completed ring $k[[t,q]]$ give $t,q$ weights $1,e$ and take the least weight. This defines a valuation on the fraction field by multiplicativity of leading forms. On $M$ its value group is $\Z$ since $t$ has value one. In particular this step retains the original divisor orders of $U,V$ without multiplying them by the ramification order $e$. The residue of $q/t^e$ is transcendental over $k$, as no polynomial in this ratio has vanishing leading form. Thus $s=q/h$ has transcendental residue and the valuation is trivial on $k(s)$. Both $U,V$ are powers of $t$ times units at $Q$, giving the desired row.
\end{proof}

\begin{proposition}\label{finite}
Outside the exceptions of Lemma~\ref{places}, every direction satisfying (i) obeys
\[
 d\mid |\det\Lambda|,\qquad
 \left\|\Lambda\binom{m}{n}\right\|_\infty\le Dd\le D|\det\Lambda|.
\]
\end{proposition}
\begin{proof}
Extend each valuation to $C_s M$. Its value group remains $\Z$. Indeed at any finite stage the scalar extension from $k(s)$ is finite separable. Base change of its finite \'etale algebra to the valuation ring, followed by localization at the chosen prolongation, gives a discrete valuation ring with the same uniformizer. This applies to the chosen compositum factor even if the tensor product splits. The chosen extension restricts compatibly to every finite stage. Passing to the union introduces no new values, and the valuation is trivial on $C_s$ since this field is algebraic over the trivially valued $k(s)$.

By (i) the element $R$ belongs to $C_s M$, with $R^d=Y$. Hence $v(Y)=mv(U)+nv(V)$ is divisible by $d$ for both rows. Applying the adjugate and using primitivity proves the divisibility assertion. Moreover
\[
 [C_s M:C_s(R)]\le [C_s M:C_s(T)]\le D
\]
since $C_s(R)$ contains $T$ and $k(s,T)=k(x,y)$. If $v(R)\ne0$, the restriction to $C_s(R)$ has value group $v(R)\Z$ since the valuation is trivial on $C_s$. The ramification index bound gives $|v(R)|\le D$ \cite[Tag 0EXQ]{Stacks}. This proves both inequalities.
\end{proof}

The inverse matrix therefore bounds a finite set of primitive pairs. For example, if $\Lambda$ has rows $(a,b),(c,e)$ then $|m|\le D(|e|+|b|)$ and $|n|\le D(|a|+|c|)$. Add the finitely many exceptional rational directions, testing their actual degrees afresh. This proves the finiteness claim of Theorem~\ref{plane}. All the tests refer to a supplied exact algebraic locus. For example (i) can be tested by factoring the minimal polynomial of $T$ over $C_s(Y)$ after substituting $Y=Z^d$ and looking for a linear factor. The coefficients involved lie in a finite extension of $k(s)$. If the original locus splits after extending $k(s)$ to $C_s$, the components over the generic point are conjugate. Indeed the finite relative constant extension in $M$ is separable, and over those constants $M$ is regular. A conjugation preserves rationality and pole counts, and different $d$th roots of $Y$ differ only by a root of unity. The result does not compute a locus from numerical approximations.

\paragraph{Why the exceptions must be retained.}
On a rational graph put $U=2+y$, $V=3+x+hy$ for an integer $h>1$. The two affine zero divisors give $\Lambda$ equal to the identity and $D=1$. For $s=x+hy$ take $T=y$. Then $Y=(2+T)(3+s)^h$, so $d=1$ and all three tests hold. In particular the coefficient poles are confined to $-3$ and infinity. The bound without exceptions would wrongly give $h\le1$. The divisor $V=0$ lies over $s=-3$, exactly the exceptional case of Lemma~\ref{places}.

\paragraph{Relation with Kirby's depth.}
Let $E$ be an algebraically closed exponential field and take a strong ELA-extension with a generic pair on a perfectly rotund surface in $(\mathbb G_a\times\mathbb G_m)^2$ over $E$, in the sense of \cite[Sections 5 and 8]{Kirby}. In particular the argument classes are independent modulo $E$, the graph has dimension two and each rank-one graph projection has dimension two. Here strongness means nonnegative predimension with transcendence degree over $E$ and rational dimension modulo $E$. Replace $k$ by $E$ in (i) and (ii). These two tests characterize depth one, without SC. Indeed if the arguments are generated from one element by field operations and exponentiation, list the exponential inputs of those computations and append the two arguments as inputs. Apply Lemma~\ref{cross} modulo $E$, with relative predimension nonnegative by strongness. The first nonzero tight intersection is the plane. The cyclic descent above gives (i) and (ii). Conversely the parameter $a$ of $B$ lies in the ambient algebraically closed field. From $a$ one obtains $s$, then $\e(s/d)$, then $T$ by field operations. Thus one element generates the designated tuple as required. No analytic isolation is used in this assertion.

\section{Counterexamples to the literal converse}\label{examples}
The hypothesis in \cite[Proposition 3]{Ram} requires an embedding for every direction, fixing $s$ at a transcendental constant and giving expansions
\[
 T=T_0+z,\qquad Y=Y_0+c z^2+O(z^3),\qquad cY_0\ne0
\]
over an algebraically closed constant field of characteristic zero. Such an arc is incompatible with (i). Indeed constants algebraic over $k(s)$ remain constants on extending the embedding, all roots of a unit with zero linear term have zero linear term, and a rational function of a nonconstant such root with finite value has zero linear term after cancellation. The following examples show two different failures of necessity.

\begin{proposition}\label{cubic}
The rational surface
\begin{equation}\label{ex}
 U=2+y^3,\qquad V=3+x^3
\end{equation}
in $(\mathbb G_a\times\mathbb G_m)^2$ is perfectly rotund, has a positive real exponential point, and is not of depth one. These three assertions are unconditional. Under SC the coordinates of the point constructed below are algebraically independent over $\D_1$, yet the required arc fails for $s=x$.
\end{proposition}
\begin{proof}
Take $3\le x\le6$ and $y=(\e x-2)^{1/3}$. At $x=3$ one has $y<3$ and $\e y<3+x^3$. At $x=6$ one has $y>7$ and $\e y>3+x^3$, using $8/3<\e 1<3$. Continuity gives the point. Under SC, a ratio $y/x=a/b$ with positive integers $a,b$ would give
\[
 (3+x^3)^b=(2+(a/b)^3x^3)^a.
\]
The polynomials differ by degree or constant term, forcing $x$ and $\e x$ algebraic. Thus $x,y$ are rationally independent and SC makes them algebraically independent.

Now work with the generic $x,y$ over any algebraically closed base of characteristic zero. On a generic line $mx+ny=s$, if $mn\ne0$, the rational function $Y$ has six distinct finite zeros or poles in the line parameter $T$. Indeed each cubic has three simple roots, and a collision between the two sets would make $s$ constant over the base. In either axis direction there are three distinct finite zeros or poles. In all cases $Y$ is nonconstant on the line, proving rank-one projection dimension two. Further $L_s=C_s(T)$, and a power map as in (i) would have just two points over $\{0,\infty\}$. Hence every direction fails (i). For $s=x$ and $T=y$, the function $Y=2+T^3$ has its only finite critical point at zero, of local degree three. This precludes the displayed quadratic expansion, also after adjoining further field elements.

For perfect rotundity, the graph has dimension two and additive freeness. The rank-one calculation gives strict rotundity for proper positive ranks and multiplicative freeness. Full-rank maps have finite fibers. To check Kummer genericity, for any $N\ge1$ adjoining $N$th roots of $2+y^3$ and $3+x^3$ to the generic field has degree $N^2$. Use Eisenstein first at a simple root in $y$ and then at a simple root in $x$ over the field extended in $y$ alone. Thus the full inverse image under multiplication by $N$ is irreducible, since the additive change is invertible and the root cover is finite \'etale over the smooth irreducible graph. In particular the compatible root systems have a single locus at every level. The depth assertion follows from Section~\ref{bound} and the numerical assertion from Theorem~\ref{plane}.
\end{proof}

This gives an example for \cite[Section 10, Question (5)]{Kirby} in the smallest possible number of coordinate pairs. A one-coordinate tuple generates itself. The existence question in larger dimension was already addressed by the results discussed in \cite{Nested}.

\begin{proposition}\label{ell}
There is a tight plane for which (i) holds for every direction, yet the graph field retains transcendence degree two over $\D_1$.
\end{proposition}
\begin{proof}
Take a positive point satisfying
\[
 y^2=x^3-x+1,\qquad \e y=1+\e x .
\]
Set $y=\log(1+\e x)$. At $x=1$ we have $y>1$, and at $x=2$ we have $y<2+\e(-2)<9/4<\sqrt7$. Thus a point exists with $1<x<2$. If $y/x=a/b$ for positive integers $a,b$, the cubic makes $x$ algebraic and $(1+U)^b=U^a$ makes $U$ algebraic, impossible by SC. Hence the graph field has degree of transcendence at least two, and the equations give equality. Both the additive pair and $U$ separately contribute one degree. The discriminant of $x^3-x+1$ is $-23$. Every nonzero rational linear form in $x,y$ is nonconstant on this irreducible cubic, and $U^m(1+U)^n$ is nonconstant for $(m,n)\ne(0,0)$. Thus no line is tight. We are in the additive degree-one case of Section~\ref{bound}. The smooth plane cubic has genus one, so (ii) fails in every direction. In fact $T$ is algebraic over $k(s)$, ruling out even a nonconstant $T$ on a constant-$s$ arc.
\end{proof}

\paragraph{The two-pole restriction is independent.}
Keep $\e y=1+\e x$ and instead put $y=x+1/x+1/(x-1)$. A positive point exists for $0<x<1/2$, since $1/x+1/(x-1)$ decreases from infinity to zero and crosses $\log(1+\e(-x))$. A rational ratio $y/x$ would again make $x$ algebraic and then force $U$ algebraic by the exponential relation. Thus SC gives graph transcendence degree two. Every nonzero rational linear combination of $x,y$ is nonconstant as a function of $x$, and $U$ is independent of $x$. Again there is no tight line. Here $B=k(x)$ in every direction, and $T$ is constant in $R$. Yet the three poles $0,1,\infty$ in the union for $x,y$ prevent division-free reduction. This isolates the pole condition on coefficients from the Laurent condition in $R$.

\paragraph{A positive test with a nontrivial root.}
Take $\e x=y^2$ and $\e y=3+x$. Setting $x=2\log y$ gives a solution for $1<y<2$ by opposite signs at the endpoints. A rational ratio $y/x=p/q>0$ would give $(3+x)^q=(px/q)^{2p}$, impossible as an identity. As in Proposition~\ref{cubic}, $x,y$ are algebraically independent under SC. In a mixed direction the two linear factors $y,3+x$ have distinct zeros on the generic line, and the axis cases are nonconstant too. For $s=x$ we have $d=2$ and $T=y=\e(x/2)$. All tests pass and the scalar equation is $\e(\e(x/2))=3+x$.

\section{Division within a solve}
\begin{theorem}\label{division}
Assume SC. Then $\td_{\N_1}\D_1=\aleph_0$. More explicitly, for each integer $j\ge1$ put $a_j=2j+2$ and $b_j=2j+3$. Choose any solution in $[\log a_j,\log(a_j+1)]\times[\log b_j,\log(b_j+1)]$ of
\begin{equation}\label{recip}
 \e x_j=a_j+1/y_j,\qquad \e y_j=b_j+1/x_j .
\end{equation}
Such solutions exist, and all the chosen coordinates are jointly algebraically independent over $\N_1$.
\end{theorem}
\begin{proof}
Drop the index temporarily. The maps $y\mapsto\log(a+1/y)$ and $x\mapsto\log(b+1/x)$ send the respective intervals into one another since both lower endpoints exceed one. Their composition has a fixed point. A rational ratio $y/x=p/q>0$ would give
\[
 (b+1/x)^q=(a+q/(px))^p .
\]
The pole orders at zero force $p=q$ for an identity, then the distinct constants prevent one. Again SC gives algebraic independence of $x,y$.

For $mn\ne0$ the restriction to a generic line has four distinct finite zeros or poles, so (i) fails by the argument of Proposition~\ref{cubic}. In each axis direction the restriction is a fractional linear function, and in every direction it is nonconstant. With $s=x$ we have $T=y=1/(Y-a)$, so (i) and (ii) hold but (iii) fails at $Y=a$. With $s=y$ the same argument uses $b$. Thus each plane $H_j=\Q x_j+\Q y_j$ is tight with no tight line, passes for $\D_1$ and fails for $\N_1$.

We next show the planes sum directly. Inductively assume the preceding planes do so. Their sum is tight. If $H_j$ meets it nontrivially, it is contained in it by tight intersection. Choose a preceding summand $H_i$ on which the projection is nonzero. Its kernel in $H_j$ is tight by intersection with the sum $A$ of the other summands, hence zero. Therefore
\[
 \binom{x_j}{y_j}=P\binom{x_i}{y_i}+\binom{c}{d},
 \qquad P\in\mathrm{GL}_2(\Q),\quad c,d\in A .
\]
The pair $X=x_i,Z=y_i$ is algebraically independent over $K_A$ by tightness and directness. Exponentiating the first row and raising to a common denominator $N$ gives the rational identity
\[
 \left(a_j+\frac1{P_{21}X+P_{22}Z+d}\right)^N
 =\e(Nc)(a_i+1/Z)^{NP_{11}}(b_i+1/X)^{NP_{12}} .
\]
On the affine plane the left has just two distinct parallel divisor lines. A mixed first row gives four on the right. A pure row forces the other row to use the opposite variable by parallelism, and its own nonzero first-row entry has absolute value one by multiplicity. Applying the second equation gives absolute value one for the other entry too. Thus the difference of the two $X$- or $Z$-coordinates of the left divisor lines is $\pm1/a_j$. On the right it is $\pm1/a_i$ or $\pm1/b_i$. These positive parameters are all distinct, a contradiction.

Finally, for the sum $A$ of all preceding planes, start any finite division-free scalar tower over $K_A$. Its tight endpoints intersect $H_j$ trivially. Indeed a first passage to the whole plane would give exactly the admissibility descent of Theorem~\ref{flag} with target $H_j$ and starting intersection zero. The proof there allows an arbitrary initial tight space disjoint from the target. This would contradict failure of (iii) or (i) in every direction. Thus $x_j,y_j$ stay independent over $K_A\N_1$, proving joint independence by induction. Both tower fields are countable, since at each stage the set of systems over a countable field is countable and each isolated zero set is countable by second countability.
\end{proof}

\paragraph{Allowing algebraic branches.}
If arbitrary local holomorphic algebraic branches over earlier expressions are also allowed inside a solve, every tight plane becomes scalar reducible. For a plane without tight lines, choose any direction. The minimal polynomial of $T$ over $k(s,Y)$ has nonvanishing leading coefficient and separant at the actual tuple by independence of $s,Y$ and separability. Select its local branch at $(s,Y)$ and evaluate it at $(w,\e w)$. Substitution into Lemma~\ref{iso} gives an isolated scalar solve since the first coordinate is $w$. Tight lines already suffice without this operation. This explains why the placement of algebraic closure matters.

\paragraph{Reproduction and methodology.}
The submitted ancillary file \texttt{anc/verify.py} checks the examples and the integer bound. The separate \texttt{anc/crosscheck.py} uses symbolic calculations. These are diagnostics for the arguments, without proof-assistant verification. The author directed the investigation. OpenAI ChatGPT and Codex developed the arguments, drafted the text and code, searched the literature and conducted the checks.

\end{document}